\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.08in,vmargin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Algebraic Vector Bundles on a Contractible Rational Affine Complete Intersection},pdfauthor={Sayed Barez},
 pdfsubject={Algebraic K-theory, Chow groups and motivic contractibility}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\G}{\mathbb G_m}
\newcommand{\OO}{\mathcal O}
\newcommand{\CH}{\mathrm{CH}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\cofib}{\operatorname{cofib}}
\newcommand{\cok}{\operatorname{coker}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\tr}{\mathsf t}
\newcommand{\pt}{\mathrm{pt}}
\newcommand{\ii}{\mathrm i}
\newcommand{\red}{\widetilde}
\allowdisplaybreaks[1]
\title{\LARGE Algebraic Vector Bundles on a Contractible\\[3pt] Rational Affine Complete Intersection}
\author{Sayed Barez}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We construct a smooth rational affine complete intersection $T$ of dimension $14$ over $\mathbb C$, defined by two equations in sixteen variables. Its complex points are contractible, while $\widetilde K_0(T)$ and $\mathrm{CH}^4(T)$ are both cyclic of order two. A single smooth closed subvariety represents the generators of the two groups. Every positive-degree integral Chern class of every algebraic vector bundle on $T$ vanishes, yet some bundle remains nontrivial after the addition of any number of trivial summands. For every base point and every $n\ge0$, the $n$-fold pointed projective-line suspension of $T$ has nonzero reduced integral motivic cohomology. These properties give negative answers to the generalized Serre question and to Conjecture 5.3.11 of Asok and {\O}stv{\ae}r.
\end{abstract}

\section{Introduction}

The generalized Serre question asks whether every algebraic vector bundle on a smooth
topologically contractible complex affine variety is trivial. Liu and Roy
\cite[Question~1.0.1 and Corollary~1.0.7]{LR} give an affirmative answer for rational
threefolds. A related conjecture of Asok and {\O}stv{\ae}r \cite[Conjecture~5.3.11]{AO}
predicts that for every such variety a finite number of pointed $\PP^1$-suspensions produces
an $\A^1$-contractible space. They propose that two suspensions suffice.

\begin{theorem}\label{main}
There exists a smooth integral rational affine variety $T$ cut out by two equations in
$\A^{16}_{\C}$ with $\dim T=14$ and $T(\C)$ contractible, for which
\[
 K_0(T)\simeq\Z\oplus\Z/2,\qquad
 \CH^i(T)\simeq
 \begin{cases}
 \Z&i=0,\\
 \Z/2&i=4,\\
 0&\text{otherwise}.
 \end{cases}
\]
There is an algebraic vector bundle $\mathcal V$ on $T$ such that $\mathcal V\oplus\OO_T^m$
is nontrivial for every $m\ge0$. Every algebraic vector bundle on $T$ has total Chern class
$1$ in the integral Chow ring.

For each $t_0\in T(\C)$ and each $n\ge0$ one has
\[
 \red H^{8+2n,4+n}\bigl(\Sigma_{\PP^1}^{n}(T,t_0),\Z\bigr)
                    \simeq\Z/2 .
\]
In particular none of these pointed suspensions is $\A^1$-contractible.
\end{theorem}

The construction also gives a formula with an arbitrary smooth quasi-projective complex
variety $Y$ as a parameter. The denominators below denote the images of pullback along the
projection.
\begin{theorem}\label{products}
For $T$ as constructed in Theorem~\ref{main}, exterior product with the generators of the
reduced groups induces isomorphisms
\begin{equation}\label{univ}
 \begin{aligned}
 K_0(Y)/2 &\ \xrightarrow{\ \sim\ }\ K_0(Y\times T)/K_0(Y),\\
 \CH^{i-4}(Y)/2 &\ \xrightarrow{\ \sim\ }\
                  \CH^i(Y\times T)/\CH^i(Y).
 \end{aligned}
\end{equation}
A single smooth integral closed subvariety $Z\subset T$ of codimension four gives the two
generators $[\OO_Z]$ and $[Z]$, respectively.
\end{theorem}

\subsection*{How the obstruction arises}

We compare two pairs of smooth affine varieties. The first contains two copies of an affine
quadric surface $Q$. In the second, one copy of $Q$ maps into a threefold $D$ in which its
integral homology generator becomes a class of order two. A polynomial homotopy sends the
generator of the first quadric to twice that of the second. Thus on a relative homology group
the map identifies $\Z$ with the subgroup $2\Z$ that occurs as the kernel of reduction modulo
two. On the algebraic side the same factor of two acts between two full copies of $\Z$,
leaving a cokernel of order two.

Section~\ref{sec:loc} gives the localization argument that converts this discrepancy into the
invariants of an affine variety. In Section~\ref{frame} we construct the homotopy by a change
of basis for a rank-two module. Sections~\ref{pairs} and~\ref{simul} turn it into a morphism
of affine hypersurfaces. A polynomial divided difference then gives the two equations for $T$
in Section~\ref{sec:final}, equation~\eqref{final}. The recipe uses only arithmetic over $\Q(\ii)$, where $\ii^2=-1$.
Corollary~\ref{powers} describes the rings of the self-products.
Proposition~\ref{mot} in Section~\ref{sec:motive} computes the integral motive and proves that
$K_i(\C)\to K_i(T)$ is an isomorphism for $i>0$.

\section{Localization for a modification of affine space}\label{sec:loc}

Fix a smooth quasi-projective $Y/\C$. We write $A^i(S)$ for either $\CH^i(Y\times S)$ or
$K_0(Y\times S)$, ignoring all superscripts in the $K$-theory case. Put
\[
           \red A^i(S)=A^i(S)/\operatorname{im} A^i(\pt).
\]
All homology groups are singular homology of complex points with integral coefficients. For a
map $u:E\to B$, write $H_i(B,E;u)$ for the homology of the mapping cone of $C_*(E)\to
C_*(B)$, with the convention that this is relative homology for an inclusion.

\begin{lemma}\label{loc}
Let $\pi:R\to V=\A^d$ be a morphism of smooth varieties. Let $B\subset V$ be smooth and
closed of pure codimension $c>0$. Suppose that
\begin{enumerate}
\item $\pi$ is a Zariski locally trivial affine-space bundle over $U=V\setminus B$,
\item $E'=R\times_V B$ is smooth of pure codimension $c$ in $R$ and the map of normal bundles
is an isomorphism onto the pullback,
\item $E'\to B$ factors through an affine-space bundle $E'\to E$ and a morphism $u:E\to B$ of
smooth varieties.
\end{enumerate}
There are natural isomorphisms
\begin{align}
 \red H_i(R)&\simeq H_{i+1-2c}(B,E;u), \label{top}\\
 \red A^i(R)&\simeq
       \cok\bigl(u^*:A^{i-c}(B)\to A^{i-c}(E)\bigr).
                                                        \label{K}
\end{align}
In \eqref{K} the map from $A^{i-c}(E)$ is pullback to $E'$ followed by the closed pushforward to $R$.
\end{lemma}

\begin{proof}
Compare the chain complexes for the closed supports $E'\subset R$ and $B\subset V$. Put
$U'=\pi^{-1}U$. Since $U'\to U$ is a homotopy equivalence, the cone of $C_*(R)\to C_*(V)$ is
quasi-isomorphic to the cone of
\[
            C_*(R,U')\longrightarrow C_*(V,U).
\]
The complex orientations give compatible Thom classes by the normal-bundle hypothesis.
Excision and the Thom isomorphisms identify this arrow, up to quasi-isomorphism, with the
chain map for $E'\to B$ shifted up by $2c$. One can implement the comparison by capping with
a Thom class downstairs and its pullback upstairs on tubular neighborhoods. The projections
to the supports commute up to the homotopy supplied by the tubular retractions. Replacing
$E'$ by $E$ and using the contractibility of $V$ gives \eqref{top}.

For the algebraic statement use localization after taking the product with $Y$. Denote by
$A_1^i$ either $\CH^i(Y\times -,1)$ or $K_1(Y\times -)$. The diagram of exact rows is
\[
\begin{array}{ccccccccc}
 A_1^i(U)&\longrightarrow&A^{i-c}(B)&\longrightarrow&A^i(V)&\longrightarrow&A^i(U)&\longrightarrow&0\\
 \downarrow\wr&&\downarrow&&\downarrow&&\downarrow\wr\\
 A_1^i(U')&\longrightarrow&A^{i-c}(E')&\longrightarrow&A^i(R)&\longrightarrow&A^i(U')&\longrightarrow&0 .
\end{array}
\]
The outer vertical arrows are isomorphisms by affine-bundle invariance. For $K$-theory use
localization for perfect complexes and d\'evissage \cite{Q,TT}. Regular parameters cutting
out $B$ pull back to a regular sequence cutting out $E'$, so the square is Tor-independent.
Under d\'evissage the map on supports is ordinary pullback, as also seen by pulling back the
Koszul resolution. For Chow groups use the comparison with motivic cohomology, its
localization sequence and homotopy purity for transverse morphisms of smooth pairs
\cite{Bl,MVW,ADO}.

The upper restriction $A^i(V)\to A^i(U)$ is surjective by localization and injective by
evaluation at a complex point of $U$, since $A^i(V)=A^i(\pt)$. Thus the upper boundary is
onto. The lower restriction splits via classes pulled back from $Y$, and its kernel is the
quotient of $A^{i-c}(E')$ by the image of $A^{i-c}(B)$. Affine-bundle invariance for $E'\to
E$ gives \eqref{K}.
\end{proof}

Both formulas are natural for morphisms of such diagrams that induce transverse maps of the
two smooth pairs and commute with the bundle projections. The first formula is covariant in
the diagram and the second is contravariant. The second also commutes with exterior products
from $Y$ by the projection formula.

\subsection{A hypersurface construction}

Let $g=(g_1,\ldots,g_m)^\tr$ generate the ideal of $B$ in $V$, and suppose $E\subset B$ is
the smooth zero divisor of the restriction of a polynomial $l$ on $V$. Put
\begin{equation}\label{rows}
        R(B,E)=\{(v,w)\in V\times\A^m:w^\tr g(v)=l(v)\}.
\end{equation}
Over $U$ one solves for any coordinate whose coefficient is invertible. Over $B$ the inverse
image is $E\times\A^m$. The defining differential restricts to $-dl$ on tangent vectors to
$B$ and hence is nonzero there. The inverse image of $B$ is smooth of codimension $c$ in
$R(B,E)$, and the conormal surjection is an isomorphism since both sides have rank $c$. Thus
Lemma~\ref{loc} applies. The open affine bundle is dense and rational, so $R(B,E)$ is smooth,
integral and rational of dimension $d+m-1$.

\section{A polynomial map of degree two on one end}\label{frame}

Consider the quadric surface and the threefold
\[
 Q=\{u^2+rs=1\}\subset\A^3,\qquad
 D=\{(vx-1)y=x-z^2\}\subset\A^4_{v,x,y,z}.
\]
The threefold is smooth. Away from $vx=1$ it is a graph, and on $vx=1$ one has $z^2=x\ne0$.
Write $D_j$ for the slice $x=j$. We identify $D_1$ with $Q$ by the coordinates $(z,v-1,y)$
and $D_0$ with $\A^2_{v,z}$ by $y=z^2$. Both slices are smooth divisors.

\begin{lemma}\label{homot}
There is a morphism $\mathcal H:Q\times\A^1_\lambda\to D$ whose restriction at $\lambda=0$
takes values in $D_1$ and has degree $\pm2$ on $H_2$, and whose restriction at $\lambda=1$
takes values in $D_0$. On the first slice the pullback of the eigenline of the quadric is the
square of an eigenline or its dual.
\end{lemma}

We construct the morphism explicitly. Let
\[
   \mathcal B=\Q(\ii)[u,r,s,\ell]/(u^2+rs-1),\qquad
   A=\begin{pmatrix}u&r\\\ell&-u\end{pmatrix},\qquad x=u^2+r\ell .
\]
In the free module of traceless matrices write $(a,b,c)$ for the matrix with rows $(a,b)$ and
$(c,-a)$. The plane $W$ given by
$2ua+\ell b+rc=0$ has basis
\[
                   E=(r,0,-2u),\qquad H_0=(-u\ell/2,1,-s\ell).
\]
Indeed $u,r$ generate the unit ideal and the solutions with $b=0$ are the multiples of $E$.
The plane is the trace-orthogonal complement of $A$. Left multiplication by $A$ preserves it
because $\operatorname{tr}(AV)=0$ for $V\in W$ and $A^2=xI$.

\subsection{A frame with two prescribed restrictions}

We seek an oriented basis of $W$ whose first vector equals $A$ along $x=0$, and whose two
vectors along $\ell=1$ are
\begin{equation}\label{prescribed}
                     (u,-2u^2-r,1),\qquad(1,-2u,0).
\end{equation}
The matrix
\[
               g_0=\begin{pmatrix}
                    u(s-1/2)&s\\-2u^2-r&-2u
                   \end{pmatrix}\in\SL_2(\mathcal B)
\]
gives \eqref{prescribed} in the basis $E,H_0$ on the second divisor. On the first divisor one
has $r(s-\ell)=1$. Thus
\[
 \mathcal B/(x)=\Q(\ii)[u,r,r^{-1}],\quad
 s=(1-u^2)/r,\qquad \ell=-u^2/r,
\]
and the coordinates of $A$ in the same basis are
\begin{equation}\label{desired}
                       p=\binom{u(1-u^2/2)/r}{r}.
\end{equation}

\begin{lemma}\label{basis}
There is an explicit matrix $g_{\rm fr}\in\SL_2(\mathcal B)$ with $g_{\rm fr}|_{\ell=1}=g_0$
and $g_{\rm fr}|_{x=0}\,e_1=p$, with $p$ as in \eqref{desired} and $e_1,e_2$ the standard columns.
\end{lemma}
\begin{proof}
Write $e_{ij}(a)$ for the elementary matrix with off-diagonal entry $a$ in position $ij$. For
a unit $a$ put
\[
 w(a)=e_{12}(a)e_{21}(-a^{-1})e_{12}(a)
      =\begin{pmatrix}0&a\\-a^{-1}&0\end{pmatrix}.
\]
First work on $x=0$. Set $h=-1/r$, $\tau=1-hu^2$, and
\[
 B=\operatorname{diag}(r,r^{-1})e_{12}(-u/(2r)),\qquad w_0=\binom u1.
\]
Multiplication gives
\begin{equation}\label{columns}
 B g_0 e_1=w_0-2\tau e_2,\qquad
 Bp=e_{12}(-ur\tau/2)w_0 .
\end{equation}
We will lift the change between these columns to a matrix equal to the identity at $\ell=1$.

Put
\[
 P=e_{12}(u)e_{21}(-hu)e_{12}(u)
   =\begin{pmatrix}\tau&u(1+\tau)\\-hu&\tau\end{pmatrix},
 \qquad S=\begin{pmatrix}0&1\\-h&0\end{pmatrix}.
\]
For $J=w(\ii)w(-1)=\operatorname{diag}(\ii,-\ii)$ one has
\begin{equation}\label{ratio}
      PJP^{-1}(SJS^{-1})^{-1}=-P^2=I-2\tau P .
\end{equation}
Indeed $SJS^{-1}=J^{-1}$ and $JP^{-1}J^{-1}=P$. The last equality follows from the trace and
determinant of $P$.

To realize this ratio over $\mathcal B$, write
\[
 \tau_*=1-\ell,\qquad h_*=\ell-s,\qquad
 U=\binom{\tau_*}{-h_*u},\qquad V=\binom{u(1+\tau_*)}{\tau_*}.
\]
These specialize on $x=0$ to $\tau,h$ and the two columns of $P$, respectively. For a column
$a=(a_1,a_2)^\tr$ put $N(a)=a(-a_2,a_1)$. Expand $w(\ii)w(-1)$ into six elementary factors.
Form two products $L_1,L_2$ in the original order by making the following substitutions.
\begin{equation}\label{table}
\begin{array}{c|c|c}
 \text{factor}&\text{factor of }L_1&\text{factor of }L_2\\ \hline
 e_{12}(b)&I+bN(U)&e_{21}\bigl(-b(h_*^2u^2+h_*\tau_*)\bigr)\\[2pt]
 e_{21}(b)&I-bN(V)&e_{12}\bigl(b(-u^2+r\tau_*)\bigr)
\end{array}
\end{equation}
Every factor has determinant one. At $\ell=1$ the two substitutions agree factor by factor.
At $x=0$ the first substitution is conjugation by $P$. In the second, $h^2u^2+h\tau=h$ and
$-u^2+r\tau=r=-1/h$, so it is conjugation by $S$. By \eqref{ratio}, the matrix
$L=L_1L_2^{-1}$ satisfies
\[
                        L|_{\ell=1}=I,\qquad L|_{x=0}=-P^2.
\]

Now define in $\mathcal B$
\[
 \begin{aligned}
 B_*&=e_{12}(r)e_{21}(\ell-s)e_{12}(r)\,w(-1)\,
                           e_{12}\bigl(-u(s-\ell)/2\bigr),\\
 P_*&=e_{12}(u)e_{21}(-h_*u)e_{12}(u),\qquad
 G_*=P_*\begin{pmatrix}-2&u\\0&1\end{pmatrix}.
 \end{aligned}
\]
On $x=0$, $B_*=B$ and $P_*=P$. Also $G_*w_0=w_0$ and $G_*e_2=Pw_0$ on this divisor, whence
$G_*^{-1}LG_*w_0=w_0-2\tau e_2$. It follows from \eqref{columns} that
\begin{equation}\label{frameformula}
         g_{\rm fr}=B_*^{-1}e_{12}(-ur\tau_*/2)
                            G_*^{-1}L^{-1}G_*B_*g_0
\end{equation}
has the required first column there. At $\ell=1$ we have $\tau_*=0$ and $L=I$, giving $g_{\rm
fr}=g_0$. All inversions are polynomial because the determinants are units, including $\det
G_*=-2$. In the determinant of \eqref{frameformula}, the factors $\det G_*$ and $\det
G_*^{-1}$ cancel.
\end{proof}

\subsection{The map to the threefold}

\begin{proof}[Proof of Lemma~\ref{homot}]
Direct multiplication of $E$ and $H_0$ by $-A$ gives the matrix $M_0$ in the original
basis. Using Lemma~\ref{basis}, define $z,p',y$ by
\begin{equation}\label{matrix}
 M_0=\begin{pmatrix}
         u(1+r\ell/2)&s\ell-u^2\ell^2/4\\
         r^2&-u(1+r\ell/2)
       \end{pmatrix},
 \qquad
 \begin{pmatrix} z&p'\\y&-z\end{pmatrix}
   =g_{\rm fr}^{-1} M_0 g_{\rm fr}.
\end{equation}
Thus $M_0^2=xI$, and the conjugate describes the same operator in the new frame.
Along $x=0$ one has $AE=-rA$ and $\det(A,E)=-r$ in the original basis. Since $r$ is a unit
there, $A,E$ form a basis and $AV=\det(A,V)A$ for every $V\in W$ on this divisor.
Consequently $p'=-1$ modulo $x$, as the new first vector is $A$ and the new frame has
determinant one. The regular function $v=(p'+1)/x$ therefore exists. Squaring the matrix
yields $(vx-1)y=x-z^2$.

Along $\ell=1$ the two vectors \eqref{prescribed} give the matrix
$\left(\begin{smallmatrix}0&-1\\-x&0\end{smallmatrix}\right)$.
Thus $z=0$ and $v=0$ there, using that $x=u^2+r$ is a nonzero divisor on this slice.
Substitute $\ell=(1-\lambda)s+\lambda$. At $\lambda=0$ we have $x=1$ and at $\lambda=1$ we
have $v=z=0$.

To arrange $x=0$ at the second endpoint, use the form $x+y-vxy=z^2$ of the equation of $D$.
With $a_0=1-vx$ the change
\begin{equation}\label{shear}
             (z,y)\longmapsto(z+a_0 b,\ y+2zb+a_0 b^2)
\end{equation}
fixing $x,v$ preserves this equation. The change interchanging the roles of $x,y$ also
preserves it. Apply \eqref{shear} with $b=\lambda(-x-1)/2$, then apply the second shear with
$b=\lambda$. At $\lambda=1$ the new value of $x$ is $x+2(-x-1)/2+1=0$. Both
changes are the identity at $\lambda=0$. This defines $\mathcal H$.

We compute the first endpoint. The matrix $A$ at $\ell=s$ has eigenvalues $1,-1$. Its two
eigenlines $L_+,L_-$ identify $Q$ with the variety of ordered pairs of complementary lines in
$\C^2$. The map assigning the first line is an affine-line bundle over $\PP^1$, since the
second line is a complement. In particular $c_1(L_+)$ generates $H^2(Q,\Z)$, and $L_-\simeq
L_+^\vee$ by the determinant pairing. In this splitting
\[
               W=\Hom(L_+,L_-)\oplus\Hom(L_-,L_+).
\]
These two summands are the eigenlines for left multiplication by $-A$. Thus on $Q$ the new
eigenlines are $L_+^{\otimes 2}$ and its dual. Applying the same affine-line bundle
description to $D_1$ gives the assertion on line bundles and degree.
\end{proof}

\section{Relative homology and restriction of algebraic classes}\label{pairs}

Consider the pairs
\[
\begin{array}{ll}
 X_s=Q\times\A^1_\lambda,& E_s=Q\times\{0,1\},\\
 X_t=D,& E_t=D_1\amalg D_0 .
\end{array}
\]
The map $\mathcal H$ of Lemma~\ref{homot} is a morphism of these pairs. Order the components
of $E_t$ as displayed, so the first receives the endpoint $\lambda=0$.

\begin{lemma}\label{homology}
The induced map $H_i(X_s,E_s)\to H_i(X_t,E_t)$ is an isomorphism for every $i$.
\end{lemma}
\begin{proof}
Project $D$ to $\A^3_{v,x,z}$ by forgetting $y$. This projection is an isomorphism off the
divisor $vx=1$. On the divisor it has the form
\[
     (\G)_z\times\A^1_y\longrightarrow(\G)_x\times\A^1_z,\qquad
                          (z,y)\longmapsto (z^2,z).
\]
The function $vx-1$ is a normal parameter both upstairs and downstairs, so the normal-line
map is an isomorphism. By \eqref{top} with $c=1$, $\red H_i(D)$ is the homology in degree
$i-1$ of the chain cone of the squaring map on $\C^\times$. Thus $\red H_2(D)=\Z/2$ and all
other reduced groups vanish.

We need the map $H_2(D_1)\to H_2(D)$ as well. Slicing the projection at $x=1$ is transverse
to both divisors. The support map on this slice is the fold of two affine lines at $z=1,-1$
onto the affine line parametrized by $z$. After projection away from the affine factors the
comparison of the two support maps is the commutative square
\[
\begin{array}{ccc}
 \{1,-1\}&\longrightarrow&\{\pt\}\\
 \big\downarrow&&\big\downarrow\\
 \C^\times&\xrightarrow{\ z\mapsto z^2\ }&\C^\times .
\end{array}
\]
Here the right vertical arrow selects $1$. A degree-one cone generator for the upper map is
the difference of the two points. In the bottom cone its image is homologous, up to sign, to
the square of a path from $1$ to $-1$ in the source. Indeed subtract the cone boundary of
that path. A semicircle gives a loop of winding number one, the generator modulo twice the
fundamental class. Naturality in \eqref{top} therefore identifies the map $H_2(D_1)\to
H_2(D)$ with reduction modulo two.

Now $Q$ has the homotopy type of $\PP^1(\C)$ and $D_0$ is contractible. The two relative
homology sequences yield
\[
 H_i(X_s,E_s)\simeq H_i(X_t,E_t)\simeq
 \begin{cases}\Z&i=1,3,\\0&\text{otherwise}.\end{cases}
\]
In degree one the map identifies the differences of components. In degree three the
connecting homomorphisms identify the map with
\[
 \ker\bigl(\Z\oplus\Z\xrightarrow{+}\Z\bigr)
       \longrightarrow \ker\bigl(\Z\longrightarrow\Z/2\bigr),
 \qquad (a,-a)\longmapsto\pm2a .
\]
By Lemma~\ref{homot} this maps the first lattice isomorphically onto the second.
\end{proof}

\begin{lemma}\label{alg}
For $j=s,t$ put $P_j^i=\cok(A^i(X_j)\to A^i(E_j))$ in the notation of Section~\ref{sec:loc}. Then
\begin{equation}\label{factor}
                \cok(P_t^i\to P_s^i)\simeq A^{i-1}(\pt)/2 .
\end{equation}
The map from right to left is exterior product with the reduced eigenline class on the first
component of $E_s$. This means the line minus its rank in $K_0$ and its first Chern class in Chow.
\end{lemma}
\begin{proof}
The difference of the two endpoint restrictions identifies $P_s^i$ with $A^i(Q)$, since the
image from $X_s$ is the diagonal by homotopy invariance. The image of $P_t^i$ is the set of
differences obtained by pulling classes back from the two components of $E_t$. Classes
restricted from $X_t$ have zero difference because the two pullbacks extend to $X_s$.

By the affine-line bundle $Q\to\PP^1$ and the projective bundle formula we have
\[
                  A^i(Q)=A^i(\pt)\oplus A^{i-1}(\pt)\eta ,
\]
where $\eta$ is the reduced eigenline class, with $\eta^2=0$. The same holds for $D_1$. The
affine plane $D_0$ supplies precisely the constant summand. The endpoint $Q\to D_1$ acts on
the second summand by $\pm2$ by Lemma~\ref{homot}. For $K_0$ this follows from
$(1+\eta)^{\pm2}=1\pm2\eta$, and for Chow groups from additivity of $c_1$. This proves
\eqref{factor}, including its compatibility with coefficients from $Y$.
\end{proof}

\section{A morphism between two affine hypersurfaces}\label{simul}

We use \eqref{rows} twice with $m=2$ and $c=2$. Write
\[
 q=u^2+rs-1,\quad d=(v,x,y,z),\quad F(d)=(vx-1)y-x+z^2,
 \qquad l=\lambda(\lambda-1),\quad k(d)=x(x-1).
\]
The two presentations are
\[
\begin{array}{c|c|c|c|c}
 &\text{ambient space}&\text{center}&g^\tr&\text{right side}\\ \hline
 s&\A^5_{u,r,s,\lambda,a}&X_s&(q,a-1)&l\\
 t&\A^5_{d,e}&X_t&(F,e)&k
\end{array}
\]
with the centers cut out by the two entries of $g$. Both right sides define smooth divisors
on their centers, namely $E_s,E_t$. Denote the resulting smooth six-dimensional hypersurfaces
in $\A^7$ by $R_s,R_t$.

\subsection{Lifting the center map}

Choose polynomial representatives $\bar d=(\bar v,\bar x,\bar y,\bar z)$ for the coordinates
of $\mathcal H$ in $\Q(\ii)[u,r,s,\lambda]$. Such representatives can be chosen canonically
by reducing modulo the monic polynomial $q$ in $u$. In particular, in the frame construction
the exact division by $x$ can be performed on the two coefficients of $1,u$ after reduction
by $u^2=1-rs$, since $x=1-rs+r\ell$ there.

Write $G_0=F(\bar d)/q$ and put
\begin{equation}\label{lift}
 d_0=\bar d+q(1-G_0)(0,0,\bar v\bar y-1,\bar v\bar z/2).
\end{equation}
This gives $F(d_0)=qG$ with $G=1+qC$ for a polynomial $C$. In fact
\[
             (vx-1)(vy-1)+vz^2=1+vF(d),
\]
so the derivative of $F$ in the correcting direction is $1$ modulo $q$. Expanding to first
order proves the assertion. Also
\begin{equation}\label{endpoints}
                       k(d_0)=\theta l+qJ_0
\end{equation}
with polynomial $\theta,J_0$. Modulo $q$ this follows by vanishing at both endpoints and
comaximality of $\lambda$ and $\lambda-1$. For a definite choice, reduce $k(d_0)$ first
modulo $q$ in $u$ and divide the remainder by $l$ in $\lambda$ to obtain $\theta$. Then use
\eqref{endpoints} for $J_0$.

Map the source ambient space to the target by $\phi=(d_0,aG-1)$. The matrix
\begin{equation}\label{center}
 N=\begin{pmatrix}1-aqC&q^2C\\-a^2C&1+aqC\end{pmatrix}
 \quad\text{satisfies}\quad
 N\binom{qG}{aG-1}=\binom q{a-1},\qquad \det N=1.
\end{equation}
Thus $g_s=N\phi^*g_t$. This equality identifies the scheme-theoretic inverse image of the
target center with the source center and gives the required isomorphism on conormal bundles.

\subsection{The induced map and its two effects}

For $v_s=(u,r,s,\lambda,a)$ and $w=(w_1,w_2)^\tr$, define the polynomial map of
seven-dimensional ambient spaces
\begin{equation}\label{arrow}
       h(v_s,w)=\bigl(\phi(v_s),N^\tr(\theta w+(J_0,0)^\tr)\bigr).
\end{equation}
Let $P_s$ and $P_t$ now denote the defining polynomials, explicitly
\[
   P_s(v_s,w)=w_1q+w_2(a-1)-l,\qquad
   P_t(d,e,\eta)=\eta_1F(d)+\eta_2e-k(d).
\]
Equations \eqref{endpoints} and \eqref{center} give the identity
\begin{equation}\label{off}
                            P_t\circ h=\theta P_s
\end{equation}
on the entire ambient space. In particular $h$ restricts to a morphism $f:R_s\to R_t$. The
inverse images of the centers in the hypersurfaces are $E_s\times\A^2$ and $E_t\times\A^2$.
Their projections to $E_s,E_t$ commute with $f$ and $\mathcal H$. Their normal bundles are
identified by \eqref{center} and the conormal identifications following \eqref{rows}.

\begin{proposition}\label{effects}
The morphism $f$ is an isomorphism on integral singular homology. In the opposite direction
its pullback satisfies
\begin{equation}\label{rel}
          \cok\bigl(A^i(R_t)\longrightarrow A^i(R_s)\bigr)
                 \simeq A^{i-3}(\pt)/2 .
\end{equation}
\end{proposition}
\begin{proof}
Use \eqref{top} with $c=2$ for the two hypersurfaces. Naturality gives the comparison of
relative homology groups in Lemma~\ref{homology}, with degrees shifted by three. Both
hypersurfaces are connected. In \eqref{K}, the comparison of reduced groups is $P_t^{i-2}\to
P_s^{i-2}$ in the notation of Lemma~\ref{alg}. Its cokernel is given by \eqref{factor}.
Restoring constants leaves the cokernel unchanged since pullback is the identity on the
classes from $Y$.
\end{proof}

\section{Two equations in sixteen variables}\label{sec:final}

Write $\mathbf u=(v_s,w)\in\A^7$ and use $\mathbf y=(d,e,\eta)\in\A^7$ for the target
coordinates of $h$. Let $\mathbf w\in\A^7$ be a new column, and let $t,b$ be scalars. Define
$T\subset\A^{16}_{\mathbf u,t,b,\mathbf w}$ by
\begin{equation}\label{final}
 \begin{aligned}
        P_s(\mathbf u)&=tb,\\
        \frac{P_t(h(\mathbf u)+t\mathbf w)-P_t(h(\mathbf u))}{t}
                         +\theta(\mathbf u)b&=1 .
 \end{aligned}
\end{equation}
The divided difference is a polynomial, evaluated at $t=0$ by its polynomial continuation.
Formulas \eqref{table}, \eqref{frameformula}, \eqref{matrix}, \eqref{shear}, \eqref{lift}, \eqref{endpoints},
\eqref{center} and \eqref{arrow} specify all the input polynomials.

\begin{proposition}\label{geometry}
The scheme $T$ is a smooth integral rational complete intersection of dimension fourteen. The map
\[
    \pi:T\longrightarrow V=\A^7\times\A^7,\qquad
          (\mathbf u,t,b,\mathbf w)\longmapsto
            (\mathbf u,\mathbf y)=(\mathbf u,h(\mathbf u)+t\mathbf w)
\]
is an isomorphism over $V\setminus B$ for $B=\A^7\times R_t$. Its inverse image of $B$ is the
smooth divisor $T_0=\{t=0\}$, an affine-space bundle of rank seven over $R_s$. The induced
map on supports is the graph of $f$ after this bundle projection.
\end{proposition}
\begin{proof}
Multiply the second equation of \eqref{final} by $t$ and use the first one and \eqref{off}.
The result is the polynomial identity $P_t(\mathbf y)=t$ on $T$. Over $V\setminus B$ we recover
\[
      t=P_t(\mathbf y),\qquad b=P_s(\mathbf u)/t,\qquad
                  \mathbf w=(\mathbf y-h(\mathbf u))/t .
\]
These expressions satisfy both equations.

Over $t=0$ the equations are
\[
        P_s(\mathbf u)=0,\qquad
        (dP_t)_{h(\mathbf u)}(\mathbf w)+\theta(\mathbf u)b=1.
\]
The linear functional on $\mathbf w$ is nonzero at every point of $R_s$ by smoothness of
$R_t$ and $h|_{R_s}=f$. Solving for one of the seven entries locally gives the stated bundle
in the eight variables $(b,\mathbf w)$. The two defining differentials are independent even
on the hyperplane $dt=0$. This proves smoothness and the asserted codimensions along $T_0$.
The open complement is dense, irreducible and rational, giving the claims about $T$. Finally
$P_t(\mathbf y)=t$ identifies the two normal lines, and $\mathbf y=f(\mathbf u)$ on $T_0$.
\end{proof}

\subsection{Topological contractibility}

By Proposition~\ref{geometry}, Lemma~\ref{loc} applies with $c=1$, $E=R_s$ and
$u=(\operatorname{id},f):R_s\to B$. The projection $B\to R_t$ is a homotopy equivalence.
Proposition~\ref{effects} and \eqref{top} therefore give
\[
                           \red H_i(T)=0\qquad\text{for all }i .
\]

To compute the fundamental group, any loop in $T(\C)$ can be moved off $T_0(\C)$ by
transversality. Thus $\pi_1(V\setminus B)\to\pi_1(T)$ is surjective under the identification
of the open complements. The group $\pi_1(V\setminus B)$ is normally generated by a meridian
of $B$. Indeed fill a loop by a disk in $V$ and perturb its interior to meet $B$
transversely. Cutting out small disks around the finitely many intersections expresses the
boundary loop as a product of conjugates of meridians and their inverses. These meridians are
conjugate up to orientation since $B$ is connected and smooth.

A small transverse disk at any point of $T_0$ maps to a transverse disk in $V$ with normal
coordinate $P_t=t$. Its boundary is a meridian, so the normal generator dies in $T$. Hence
$T(\C)$ is simply connected. It has the homotopy type of a CW complex, and the Hurewicz and
Whitehead theorems give contractibility.

\subsection{The algebraic generators}

\begin{proof}[Proof of Theorem~\ref{products}]
Under affine-bundle invariance for $B\to R_t$ the pullback along $u$ above is $f^*$. By
\eqref{K} and \eqref{rel},
\[
 \red A^i(T)\simeq
  \cok\bigl(A^{i-1}(R_t)\longrightarrow A^{i-1}(R_s)\bigr)
                  \simeq A^{i-4}(\pt)/2 .
\]
The two applications of \eqref{K} contribute codimensions two and one. The remaining degree
comes from the eigenline of Lemma~\ref{alg}.

Choose a closed fiber $\ell_0\simeq\A^1$ of the eigenline projection $Q\to\PP^1$ in the
component $\lambda=0$ of $E_s$. Its cycle class and the class of its structure sheaf are
pullbacks of the point classes on $\PP^1$. They give the reduced eigenline classes up to
sign, by the exact sequence of a point on $\PP^1$. In the first application of \eqref{K} we
pull $\ell_0$ back to $\ell_0\times\A^2$ on the support in $R_s$ and then push it into $R_s$.
In the last application we take its inverse image in $T_0$ and push forward to $T$. Denote
the resulting closed subvariety by $Z$.

The variety $Z$ is an affine-space bundle of rank seven over $\A^3$, so it is smooth and
integral of dimension ten. At each stage the pullback is flat and the pushforward is a closed
immersion. Thus the resulting classes are exactly $[Z]$ and $[\OO_Z]$ up to sign. All
operations commute with exterior products from $Y$, proving \eqref{univ}.
\end{proof}

\subsection{Vector bundles and suspensions}

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
Take $Y=\pt$ in Theorem~\ref{products}. Splitting off the constant classes gives the claimed
$K_0$ and Chow groups. In particular $\epsilon=[\OO_Z]$ is nonzero of order two in the kernel
of rank. The regular immersion $Z\hookrightarrow T$ has codimension four, so Riemann--Roch
without denominators \cite[Theorem~15.3]{Fu} gives
\[
                      c_4(\epsilon)=(-1)^3\,3!\,[Z]=0 .
\]
All other positive-degree Chern classes vanish because their Chow groups vanish. Every bundle
on $T$ has class equal to its rank or its rank plus $\epsilon$, whence every total Chern
class is $1$ in the integral Chow ring.

Since $T$ is smooth and affine, $\epsilon$ is a difference of classes of vector bundles. Any
finite projective module is a direct summand of a finite free module. Adding a complement of
the negative term to both terms gives
\[
                    \epsilon=[\mathcal V]-[\OO_T^{\,r}]
                        \qquad\text{with }\operatorname{rank}\mathcal V=r .
\]
If $\mathcal V\oplus\OO_T^m$ were trivial for some $m\ge0$, then $\epsilon$ would be zero.

For any $t_0\in T(\C)$ we have
\[
       \red H^{8,4}((T,t_0),\Z)=\CH^4(T)\simeq\Z/2
\]
because the field summand in this bidegree vanishes. The pointed space $(\PP^1,\infty)$ is
the motivic sphere of bidegree $(2,1)$. The suspension isomorphism for reduced motivic
cohomology \cite{MVW} gives
\[
 \red H^{8+2n,4+n}\bigl(\Sigma_{\PP^1}^n(T,t_0),\Z\bigr)
                   \simeq \red H^{8,4}((T,t_0),\Z)
\]
for every $n\ge0$. An $\A^1$-contractible pointed space has zero reduced motivic cohomology.
This proves the last assertion.
\end{proof}

\begin{corollary}\label{powers}
For $m\ge1$, both rings $K_0(T^m)$ and $\CH^*(T^m)$ have the presentation
\[
              \Z[\epsilon_1,\ldots,\epsilon_m]/
                       (2\epsilon_j,\epsilon_j^2\mid 1\le j\le m),
\]
where the generators have codimension four in Chow. The rank-zero ideal of $K_0(T^m)$ has
order $2^{2^m-1}$ and nilpotence index $m+1$. Every algebraic vector bundle on $T^m$ has
total Chern class $1$.
\end{corollary}
\begin{proof}
The Chow generator has square zero by degree. In $K_0(T)$ the rank-zero class $\epsilon$ is
nilpotent. Indeed, take a finite open cover trivializing $\mathcal V$. On each open the class
restricts to zero, so it lifts to $K$-theory with support in the complement by localization
\cite{TT}. Multiplying these lifts using derived tensor product gives a class supported on
the empty intersection of the complements. Thus a power of $\epsilon$ vanishes. Since
$\epsilon^2$ is either zero or $\epsilon$, it must be zero.

Apply \eqref{univ} inductively to obtain the ring presentations. In each step the old summand
splits off by a point and the new summand is its reduction modulo two times the new
generator. The nonempty square-free monomials give an $\mathbb F_2$-basis of the rank-zero
ideal, including the nonzero product of all $m$ generators. Each generator is pulled back
from one factor. The integral universal polynomials for Chern classes of tensor products,
together with the Whitney formula for sums and differences, now give the final assertion.
\end{proof}

\section{The integral motive and positive algebraic K-groups}\label{sec:motive}

We give a further calculation that explains why the torsion appears in degree zero. The
proofs of Theorems~\ref{main} and~\ref{products} are independent of this calculation.

Use geometric motives over $\C$ with integral coefficients, and write $M(X)$ for the motive
of $X$. The reduced motive is the fiber of the structure map $M(X)\to\Z$ for a connected
variety with a point. We take cofibers of diagrams in the stable category of motivic
complexes, so a square induces a map of the two horizontal cofibers. Its cofiber is the total
cofiber. We write $\Z/2(a)$ for the cone of multiplication by two on $\Z(a)$.

\begin{proposition}\label{mot}
There is an isomorphism
\begin{equation}\label{motcone}
        \red M(T)\simeq\cofib\bigl(\Z/2(4)[6]
                      \xrightarrow{\ \beta\ }\Z/2(5)[6]\bigr),
\end{equation}
where $\beta$ induces an isomorphism on integral Betti realization. In particular
\[
  \red\CH^a(T,i)\simeq
     \begin{cases}
      \Z/2 & (a,i)=(4,0),\\
      0 &\text{otherwise},
     \end{cases}
 \qquad K_i(\C)\xrightarrow{\ \sim\ }K_i(T)\quad (i>0).
\]
Here the tilde on higher Chow groups removes the summand pulled back from the point.
\end{proposition}
\begin{proof}
The motivic version of the comparison in Lemma~\ref{loc} is
\begin{equation}\label{comparison}
        \red M(R)\simeq
              \cofib\bigl(M(E)\longrightarrow M(B)\bigr)(c)[2c-1].
\end{equation}
Indeed the two open motives agree. The Gysin triangles for the two smooth pairs identify the
cofiber of $M(R)\to M(V)$ with the cofiber of the support map twisted by $c$ and shifted by
$2c$. As $M(V)=\Z$, passage to the reduced motive removes one shift. Transverse functoriality
follows from homotopy purity \cite[Theorem~2.3.1]{ADO} and the motivic Thom isomorphism
\cite{MVW}. In the applications the normal bundles are trivialized by the indicated equations.

Put $P_1=\Z(1)[2]$ and $A_2=\Z/2(2)[2]$. The affine-line bundle over $\PP^1$ gives $\red
M(Q)=P_1$. The projection of $D$ used in Lemma~\ref{homology} gives $\red M(D)=A_2$ by
\eqref{comparison}. Indeed the squaring map on $\G$ acts as multiplication by two on $\red
M(\G)=\Z(1)[1]$ and as the identity on the constant summand.

Consider the square of motives obtained from $E_s\to X_s$ and $E_t\to X_t$ by the vertical
maps induced by $\mathcal H$. Map it to the square of the motives of connected components.
The latter has zero total cofiber, since the two vertical maps on components are
isomorphisms. Hence taking termwise fibers over the components preserves the total cofiber.
In the resulting square the horizontal arrows are
\[
             P_1\oplus P_1\xrightarrow{+} P_1,
                  \qquad P_1\longrightarrow A_2 .
\]
Write $C_t$ for the cofiber of the second arrow. The first cofiber is $P_1[1]$, with
connecting map given by the anti-diagonal. In the composite
\[
                    P_1[1]\xrightarrow{\alpha} C_t
                               \xrightarrow{\partial} P_1[1]
\]
the first map comes from the square and the second is the boundary of the lower triangle.
Their composite is multiplication by $\pm2$, by naturality of the connecting map and the
first endpoint of Lemma~\ref{homot}. Equivalently, $\operatorname{End}(P_1)=\Z$ and the
integer is detected on Betti realization.

The cofiber of $\partial$ is $A_2[1]$, while that of $\partial\alpha$ is $(P_1/2)[1]$. The
triangle for a composite therefore identifies the total cofiber $\cofib(\alpha)$ with
\[
                     \cofib\bigl(P_1/2\longrightarrow A_2\bigr),
                     \qquad P_1/2=\Z/2(1)[2].
\]
Apply \eqref{comparison} first to the map of the two hypersurfaces, using $c=2$, and then to
\eqref{final}, using $c=1$. In the latter application the projection $\A^7\times R_t\to R_t$
identifies the graph map on supports with $f$. The combined twist is three and the shift is
four, giving \eqref{motcone}. Contractibility of $T(\C)$ implies that the reduced Betti
realization vanishes \cite{betti}. Hence the arrow $\beta$ becomes an isomorphism.

For clarity, cancellation and the triangle for multiplication by two give
\[
 \Hom\bigl(\Z/2(t),\Z(a)[j]\bigr)
               \simeq H^{j-1}(\C,\Z/2(a-t)).
\]
The shift by one comes from dualizing the two-term resolution of $\Z/2$. For nonnegative
weight $a-t$ the group on the right vanishes unless $j=1$, in which case comparison with
Betti cohomology gives an isomorphism to $\Z/2$. In degrees at most the weight this follows
from the finite-coefficient comparison theorem \cite[Theorem~6.17]{V} and the fact that $\C$
is algebraically closed. In degrees above the weight it follows from the dimension of cycles
in the higher Chow complex of a field \cite[Theorem~19.1]{MVW}. Negative weights give zero.

Apply $\Hom(-,\Z(a)[2a-i])$ to \eqref{motcone}. For $a\ge5$ the two terms give equal groups
in every shift and $\beta^*$ is an isomorphism by comparison with Betti realization. For
$a<4$ both terms vanish. For $a=4$ only the first term can contribute, shifted once more by
the cofiber, giving $\Z/2$ at $i=0$. This proves the higher Chow assertion.

Finally the strongly convergent motivic spectral sequence \cite[Theorem~13.6]{FS},
\cite[Remark~11.3.4]{L} has the form
\[
                    E_2^{p,q}=\CH^{-q}(T,-p-q)
                           \ \Longrightarrow\ K_{-p-q}(T).
\]
A point of $T$ splits off the spectral sequence of the ground field by functoriality. The
complementary spectral sequence has only the entry $(p,q)=(4,-4)$, of order two. All positive
$K$-groups therefore come from $\C$.
\end{proof}

\end{document}